\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{corollary}[theorem]{Corollary}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\tr}{tr}

\newcommand{\ket}[1]{|#1\rangle}\newcommand{\bra}[1]{\langle#1|}
\title{The entropy budget of a quantum machine:\\ a sharp heat and purification frontier}
\author{John Tripodo}\date{23 December 2026}
\begin{document}\maketitle
\begin{abstract}
For finite-dimensional Markovian quantum machines with detailed-balance jump pairs, we determine the exact dimension-independent upper frontier of reservoir entropy flux at a prescribed rate of system entropy change. The parameters are a cap $Y$ on the entropy carried by one jump and an operator-norm coupling budget $\Gamma$ for the specified baths. Although an arbitrary machine can be interacting, entangled and coherently controlled, a single thermal qubit attains the entire frontier. It implies a sharp Hamiltonian-controlled steady heat ceiling and a maximal instantaneous purification rate tending to $W(1/e)\Gamma$ nats per unit time as $Y\to\infty$. Efficient adaptive measurements and resets can raise steady heat output; we determine the exact long-run frontier in terms of net conditional entropy removed, not the number of recorded bits. Combining this ceiling with entropy injected by unital noise gives a necessary entropy-removal budget for retaining quantum information. A separate written-proof section gives storage consequences. We provide a Lean verification of the central thermal frontier, finite-time trajectory inequality, finite synchronized record-tree bound, literal feedback-cycle construction, and entropy charges for general efficient Kraus measurements and subsystem resets. The remaining quantum-information storage inequalities are explicitly distinguished.
\end{abstract}

\section{Introduction}
A refrigerator, a driven processor and a quantum memory may have radically different internal dynamics. They share one accounting problem: how rapidly can entropy enter, leave or be removed from the machine? The familiar lower constraint is the second law. Here we seek an upper constraint once the strength of the thermal interaction and the entropy per jump are bounded.

The key observation is that the entropy derivative and the reservoir flux of an arbitrary quantum state can be represented by a subprobability mixture of two-level transitions. Crucially, the mixture has a budget set by the specified jump operators, rather than by the state or its Hilbert-space dimension. A single support-line argument then shows that the entire upper boundary is already realized by the qubit at the largest allowed jump entropy. In particular, for $Y>0$ the long-run entropy flux without external entropy-removing operations is at most
\[
 \Gamma \frac{Y}{2}\tanh\frac{Y}{2}.
\]
This is a statement about the specified detailed-balance bath model, not all heat generated by control electronics or strongly coupled systems, and not a limit on instantaneous energy exchange in arbitrary non-Markovian dynamics.

The proof separates three questions: the sharp local frontier (Section 3), its integration with and without feedback (Sections 3--4), and the entropy budget needed to store a quantum state (Sections 5--6).

\section{Setting}
Let $\rho$ evolve on a finite-dimensional space by
\[
 \dot\rho=-i[H(t),\rho]+\sum_k\Bigl(K_k\rho K_k^\dagger-\tfrac12\{K_k^\dagger K_k,\rho\}\Bigr)+\mathcal N_t(\rho),
\]
with a piecewise-continuous time-dependent Hamiltonian (or more generally whenever the stated evolution is well defined). The \emph{thermal jumps} $K_k$ come in pairs $K_{-k}=e^{-s_k/2}K_k^\dagger$, $k>0$, where $s_k>0$ is the entropy delivered to a reservoir by $K_k$ (local detailed balance). The \emph{neutral noise} $\mathcal N_t$ is any generator that is unital, such as dephasing or depolarization. It never lowers the entropy and delivers nothing to the reservoirs. Put
\[
 q=\sum_{k>0}s_k\,\tr\rho\bigl(K_k^\dagger K_k-K_{-k}^\dagger K_{-k}\bigr),\qquad Y\ge\max_ks_k,\qquad
 \Gamma=\Bigl\|\sum_{k>0}(1+e^{-s_k})\{K_k,K_k^\dagger\}\Bigr\| ,
\]
with the operator norm. This is a budget for the physically specified jump-pair representation of the baths; no representation-independent assertion about a general Lindblad generator is needed. We assume $Y>0$ and $\Gamma>0$ in formulas involving division; if all thermal jumps vanish, $J=q=0$. For $n$ qubits with jumps $\sqrt{a_j}\sigma_-^{(j)}$ and their thermal partners, $\{\sigma_-,\sigma_+\}=1$ gives $\Gamma=\sum_ja_j(1+e^{-s_j})=\sum_j1/T_1^{(j)}$. We take $\Gamma$ and $Y$ constant in time. For time derivatives we use differentiable Hermitian density paths, locally contained in a compact positive spectral interval with bounded velocity. These hypotheses hold locally for regular $C^1$ full-rank paths. On finite intervals we require the integrability needed to integrate heat and entropy derivatives. The formalized unital noise has a (possibly time-dependent) Lindblad representation with $\sum_j L_j L_j^\dagger=\sum_j L_j^\dagger L_j$. For a state of full rank write $\dot S=J+N$, where $J$ is the contribution of the thermal jumps to the rate of the von Neumann entropy and $N\ge0$ that of the neutral noise. The second law is $q+J\ge0$ \cite{Spohn}.

\section{Every machine is a mixture of qubits}
For $s>0$ let $f_s=1/(1+e^s)$ and, for $0<u<1$,
\[
 i_s(u)=(u-f_s)\log\frac u{1-u},\qquad q_s(u)=s\,(u-f_s).
\]
These are the entropy rate and the entropy flux of one qubit with $\Gamma=1$, thermal jumps of size $s$ and a diagonal state with excited population $u$.

\begin{lemma}[Reduction]\label{lem:red}
For every state of full rank there are weights $\nu_\alpha\ge0$ with $\sum\nu_\alpha\le1$, and numbers $u_\alpha\in(0,1)$, $s_\alpha\in(0,Y]$, such that
\[
 J=\Gamma\sum_\alpha\nu_\alpha\,i_{s_\alpha}(u_\alpha),\qquad q=\Gamma\sum_\alpha\nu_\alpha\,q_{s_\alpha}(u_\alpha).
\]
\end{lemma}
\begin{proof}
Let $\rho=\sum_xp_x\ket x\bra x$ and $w=|\bra xK_k\ket y|^2$ for $k>0$. As $\dot S=-\tr\dot\rho\log\rho$, the pair $\pm k$ and the ordered pair $(x,y)$ contribute
\[
 \bigl(w\,p_y-e^{-s}w\,p_x\bigr)\log\frac{p_y}{p_x}\ \text{ to }J,\qquad s\bigl(w\,p_y-e^{-s}w\,p_x\bigr)\ \text{ to }q,\qquad s=s_k.
\]
With $u=p_y/(p_x+p_y)$ and $c=(1+e^{-s})\,w\,(p_x+p_y)$ these are $c\,i_s(u)$ and $c\,q_s(u)$. The sum of all $c$ is $\tr\rho\sum_k(1+e^{-s_k})\{K_k,K_k^\dagger\}\le\Gamma$.
\end{proof}

Write $f=f_Y$. The function $i_Y$ is convex on $(0,1)$, since $u^2(1-u)^2\,i_Y''(u)=u(1-2f)+f>0$. It vanishes at $f$ and at $\frac12$, and has its minimum
\[
 -\kappa(Y)=\min_{f<u<1/2}(u-f)\log\frac u{1-u}
\]
at some $u_*\in(f,\frac12)$. On $[u_*,1)$ it increases from $-\kappa(Y)$ to $\infty$. Define $F_Y$ on $[-\kappa(Y),\infty)$ by
\[
 F_Y\bigl(i_Y(u)\bigr)=q_Y(u),\qquad u_*\le u<1 .
\]
It is increasing and concave, because $q_Y$ is affine and $i_Y$ is increasing and convex. Its value and slope at zero are
\begin{equation}\label{eq:tangent}
 F_Y(0)=\tfrac Y2\tanh\tfrac Y2,\qquad F_Y'(0)=\tfrac Y2\coth\tfrac Y2,\qquad \sup F_Y=\frac Y{1+e^{-Y}} .
\end{equation}

\begin{theorem}[Exact heat ceiling]\label{thm:main}
For every state of full rank, $J\ge-\kappa(Y)\Gamma$ and
\[
 q\ \le\ \Gamma\,F_Y\!\left(\frac J\Gamma\right)\ \le\ \Gamma\,F_Y\!\left(\frac{\dot S}\Gamma\right)\ \le\ \frac\Gamma2\,Y\tanh\frac Y2+\frac Y2\coth\frac Y2\;\dot S .
\]
Every point of the graph of $F_Y$ is attained by one qubit, and by any number of qubits with independent baths and $s_j=Y$ for all $j$.
\end{theorem}
\begin{proof}
First, $i_s(u)\ge-\kappa(Y)$: a negative value can occur only for $f_s<u<1/2$, where $f_s\ge f_Y$ and
$-i_s(u)=(u-f_s)|\log(u/(1-u))|\le-i_Y(u)$.

For every nonnegative supporting slope $\lambda$, put
\[
 h_s(u)=q_s(u)-\lambda i_s(u)
       =(u-f_s)\left(s-\lambda\log\frac{u}{1-u}\right).
\]
If $u\le f_s$, then $h_s(u)\le0$ because the logarithm is negative. If $u>f_s$ but the second factor is nonpositive, the same conclusion follows. Otherwise both factors are positive and each increases when $s$ is increased to $Y$. Consequently
\[
 h_s(u)\le\max\{0,h_Y(u)\}\le\sup_{0<v<1}h_Y(v).
\]
The supremum is positive since $h_Y(1/2)=Y(1/2-f_Y)>0$. The right branch of $i_Y$ represents $F_Y$; any omitted left-branch point has the same first coordinate and a smaller second coordinate. Thus the supremum is exactly the support value of $F_Y$ at slope $\lambda$.

By Lemma~\ref{lem:red}, averaging the support inequality and placing unused weight at $(0,0)$ bounds $q-\lambda J$ by $\Gamma$ times this support value. Take the supporting slope at $J/\Gamma$ on the concave increasing frontier; at the left endpoint take the limit from its interior. This proves the first inequality. Since $N\ge0$, monotonicity gives the second and the tangent at zero gives the third. A diagonal qubit with jump entropy $Y$ realizes each frontier point directly, and identical independent copies give the same normalized point. 
\end{proof}

\begin{corollary}[Processors under Hamiltonian control]\label{cor:proc}
For any initial state and any control $H(t)$, the flux exported during a time $\tau$ is at most $\Gamma\tau F_Y\bigl(\frac{S(\tau)-S(0)}{\Gamma\tau}\bigr)$. The long-time average of $q$ is at most $\frac\Gamma2Y\tanh\frac Y2$. For $n$ qubits with independent baths at temperature $T$, the long-time average heat to the baths, counted as $\hbar\omega_j$ per jump, is at most
\[
 \frac12\sum_{j=1}^n\frac1{T_1^{(j)}}\;\hbar\omega_{\max}\tanh\frac{\hbar\omega_{\max}}{2k_BT}.
\]
For equal frequencies this constant is a sharp supremum for every $n$ within the idealized generator model.
\end{corollary}
\begin{proof}
For a state of full rank integrate Theorem~\ref{thm:main} and use Jensen's inequality. Full rank persists, and other initial states follow by continuity of both sides. $S$ is bounded, which gives the long-time statement. Strong resonant driving of independent qubits approaches the maximally mixed state as its strength grows, and the flux approaches the bound. For example, a single amplitude-damped qubit driven by $H=\Omega \sigma_x/2$ has longitudinal stationary Bloch component $z=z_{\rm eq}/(1+2\Omega^2/\Gamma^2)$, where $z_{\rm eq}$ is its undriven thermal value, using longitudinal relaxation $\Gamma$ and transverse relaxation $\Gamma/2$. This follows by solving the two linear stationary Bloch equations $\dot y=-\Gamma y/2-\Omega z$ and $\dot z=\Omega y-\Gamma(z-z_{\rm eq})$. Thus $u\to1/2$ as $|\Omega|\to\infty$ and the stationary flux approaches $\Gamma q_Y(1/2)$. This is an idealized limiting-control argument, not a finite-drive equality or a statement about unmodeled control dissipation.
\end{proof}
At $5$\,GHz, $20$\,mK and $T_1=100\,\mu$s, a thousand qubits send at most about $1.7\times10^{-17}$\,W to these baths. Heat in wiring, amplifiers and control electronics is outside the statement. Interactions can make one qubit run hotter than its own share, numerically almost twice, by draining others through it. They cannot raise the total.

\begin{corollary}[Purification]\label{cor:cool}
Thermal jumps lower the entropy of any system at a rate of at most $\kappa(Y)\Gamma$, whatever the Hamiltonian, the interactions and the state. The constant is optimal, increases with $Y$ and tends to $W(1/e)=0.27846\ldots$, with $W$ the Lambert function. In bits this is at most $0.4018$ per qubit per $T_1$.
\end{corollary}
\begin{proof}
The scalar maximum in the definition of $\kappa(Y)$ is attained between $f_Y$ and $1/2$. As $Y$ increases, $f_Y$ decreases and the objective $(u-f_Y)\log((1-u)/u)$ increases at each fixed $u<1/2$, so $\kappa(Y)$ is monotone. It is bounded above by the zero-temperature maximum; evaluating at a fixed maximizing $u$ for that limiting objective gives the matching lower limit. For $f=0$ the maximum of $u\log\frac{1-u}u$ satisfies $\log\frac{1-u}u=\frac1{1-u}$. Its value $v=\frac u{1-u}$ obeys $v e^{v}=e^{-1}$, because $-\log v=1+v$.
\end{proof}

\begin{remark}[Collective baths]
For a collective jump $\sqrt a\,J_-$ of $n$ spins, $\Gamma\le2a(1+e^{-Y})\frac n2(\frac n2+1)$, which is of order $n^2$. The extra heat is real. In the maximally mixed state of the symmetric sector, approached by strong collective driving, the flux exceeds the ceiling $\frac{na}2(1-e^{-Y})Y$ of independent baths by the factor $(n+2)/3$. So a collective advantage must be built into the bath coupling. A Hamiltonian cannot create it. Scaling bounds with this $n^2$ are in \cite{Kamimura}.
\end{remark}
\begin{proposition}[Relaxation spectrum]
If $[G_k,K_k]=-\omega_kK_k$ with $G_k$ Hermitian and $\omega_k\ne0$ for each thermal jump, then $\Gamma\le-\tr\mathcal L/N$, where $\mathcal L$ is the generator and $N$ the dimension. So Theorem~\ref{thm:main} contains the bandwidth law of \cite{Bandwidth} for energy-changing jumps.
\end{proposition}
\begin{proof}
It is enough that $\|Kv\|^2+\|K^\dagger v\|^2\le\|K\|_2^2$ for unit $v$, since $-\tr\mathcal L=\sum_k(N\|K_k\|_2^2-|\tr K_k|^2)$ over all jumps, each term is nonnegative, and $\tr K_k=0$ for thermal jumps. Write $v=\sum_ja_je_j$ with unit $e_j$ in different eigenspaces of $G$ and complete the $e_j$ to an orthonormal eigenbasis. $Kv=\sum_ja_jKe_j$ and $K^\dagger v=\sum_ja_jK^\dagger e_j$ are orthogonal sums. A matrix element $\bra gK\ket e$ enters the first with weight $a_j^2$ if $e=e_j$ and the second with weight $a_{j'}^2$ if $g=e_{j'}$. As $\omega\ne0$, $j\ne j'$, and $a_j^2+a_{j'}^2\le1$.
\end{proof}

\section{Maxwell's demon has a ceiling too}
Now let the machine also be operated from outside. At chosen times an operation acts on the system: a unitary, a measurement whose outcome is recorded, or the reset of a qubit to a fixed pure state. Its choice may depend on the whole record $m$, and so may $H(t)$. Let $\rho_m$ be the state given the record and $S_c=\sum_mp_mS(\rho_m)$. Let $\mathcal I$ be the sum of the amounts by which the operations lower $S_c$. A measurement is \emph{efficient} if each recorded outcome has one Kraus operator.

\begin{lemma}\label{lem:bits}
An efficient measurement lowers $S_c$ by at most the Shannon entropy of its outcome given the earlier record. Resetting a subsystem of dimension $d_A$ to a fixed pure state lowers it by at most $\log d_A$; for a qubit this is $\log2$. Both statements hold even for singular density matrices and for a reset subsystem entangled with its complement.
\end{lemma}
\begin{proof}
The map $\ket\psi\mapsto\sum_rM_r\ket\psi\otimes\ket r$ is an isometry, and dephasing the register does not lower entropy. The resulting block-diagonal entropy is $H(p)+\sum_rp_rS(\rho_r)$, with zero-weight terms taken as zero. Thus $S(\rho)\le H(p)+\sum_rp_rS(\rho_r)$. For a reset of $A$ preserving its complement $B$, the output entropy equals $S(\rho_B)$, by isometric embedding; subadditivity gives $S(\rho_{AB})-S(\rho_B)\le S(\rho_A)\le\log d_A$. Averaging over earlier records gives the claimed bounds.
\end{proof}

\begin{theorem}[Ceiling with feedback]\label{thm:demon}
For every adaptive protocol of duration $\tau$, the mean exported flux satisfies
\[
 S_c(0)-S_c(\tau)-\mathcal I\ \le\ Q\ \le\ \Gamma\tau\,F_Y\!\left(\frac{\mathcal I+S_c(\tau)-S_c(0)}{\Gamma\tau}\right).
\]
So if entropy is removed at a mean rate $\bar\imath$, then in the long run $q\le\Gamma F_Y(\bar\imath/\Gamma)\le\frac\Gamma2Y\tanh\frac Y2+\frac Y2\coth\frac Y2\,\bar\imath$. For efficient measurements without resets, $\bar\imath$ is at most the entropy rate of the record. For each $\bar\imath\ge0$ the first of these long-time bounds is optimal.
\end{theorem}
\begin{proof}
Between operations each $\rho_m$ obeys Theorem~\ref{thm:main}. The total of $J+N$, averaged over records and integrated over time, is $\mathcal I+S_c(\tau)-S_c(0)$. As $N\ge0$ and $F_Y$ is concave and increasing, Jensen's inequality over time and records gives the upper bound. The lower bound uses $q\ge-J\ge-(J+N)$. States without full rank are handled by continuity on each interval.

For optimality let a qubit with $\Gamma=1$ have excited population $u>\frac12$ and wait a short time $h$. The population falls to $u-(u-f)h+O(h^2)$. Exactly, its relaxed population is $z=f+(u-f)e^{-h}$, between $1-u$ and $u$ for small $h$. Put $\alpha=(u-z)/(2u-1)$. The two desired diagonal post-measurement states of populations $u$ and $1-u$ have mixture weights $1-\alpha,\alpha$, and their mean is the relaxed state. An efficient diagonal measurement realizes this mixture: for each basis coordinate $j$, let its Kraus diagonal entry for outcome $r$ be $\sqrt{p_r p^{(r)}_j/p_j}$, where $p_j>0$ are the relaxed populations and $p^{(r)}_j$ the desired populations. The mixture identity gives Kraus completeness coordinatewise. In the second case apply a flip. The population is again $u$. The measurement is efficient and the drop in entropy is $(u-f)h\log\frac u{1-u}+O(h^2)=i_Y(u)h+O(h^2)$, while the exported flux is $q_Y(u)h+O(h^2)$. The state before every wait is exactly the same qubit in both branches after the conditional flip. Hence every finite record has the same normalized qubit state at the start of its next cycle. The product weights of all binary records sum to one, so for $M$ cycles the expected integrated heat and entropy removed are exactly $M$ times their one-cycle values. Dividing by $Mh$ gives rates independent of any positive integer $M$, even when $M$ depends on $h$. As $h\downarrow0$ this traces the graph of $F_Y$ for all $\bar\imath>0$; the point $\bar\imath=0$ follows by approaching $u=1/2$. For a prescribed positive coupling scale, rescale the single jump and the time parameter together; the ratios are unchanged.
\end{proof}
Without the demon the ceiling is $F_Y(0)$ per unit of $\Gamma$. With unlimited information it is $\sup F_Y$. The ratio is $2/(1-e^{-Y})$, which tends to $2$ for large quanta. The price is exact in entropy removed. It is not exact in recorded bits: in this protocol the entropy rate of the record diverges as $h\to0$. The first nats buy the most, $\frac Y2\coth\frac Y2$ of extra flux each. The lower bound on $Q$ is the second law with feedback \cite{Sagawa}.

\section{The price of a logical qubit}
A memory $Q$ of $n$ qubits holds quantum information about a reference $R$ on which nothing acts. For a state of $QR$ let $I(R{:}Q)$ be the mutual information and $I_c=S(Q)-S(QR)$ the coherent information, in nats. Let $T_j$ replace qubit $j$ by the maximally mixed state and let $\Delta_j$ dephase it completely in some basis. Depolarization at rate $\gamma$ is $\gamma\sum_j(T_j-1)$, and pure dephasing with time $T_\varphi$ is $T_\varphi^{-1}\sum_j(\Delta_j-1)$. The bases may vary with $j$ and with time. So $\gamma$ is the rate of replacement, $\frac34\gamma$ the rate of Pauli errors, and $T_\varphi$ excludes relaxation, $1/T_2=1/(2T_1)+1/T_\varphi$ for a bath.

\begin{lemma}[Noise attacks what is stored]\label{lem:noise}
For every state of full rank on $QR$, depolarization raises $S(QR)$ at a rate of at least $\gamma\,I(R{:}Q)\ge2\gamma I_c$, and dephasing at a rate of at least $I_c/T_\varphi$.
\end{lemma}
\begin{proof}
For a unital channel $\Phi$, the generator $\Phi-1$ changes the entropy at the rate
\[-\tr\Phi(\rho)\log\rho-S(\rho)=S(\Phi\rho)+D(\Phi\rho\|\rho)-S(\rho)\ge S(\Phi\rho)-S(\rho).\]

\emph{Depolarization.} $S(T_j\rho)-S(\rho)=\log2-S(j|Q_{\ne j}R)$. By strong subadditivity and the chain rule $\sum_jS(j|Q_{\ne j}R)\le S(Q|R)$. So the sum over $j$ is at least $n\log2-S(Q|R)=n\log2-S(Q)+I(R{:}Q)\ge I(R{:}Q)$. Finally $I(R{:}Q)=S(R)+I_c$, and $S(R)\ge I_c$ by the Araki--Lieb inequality.

\emph{Dephasing.} $S(\Delta_j\rho)-S(\rho)=D(\rho\|\Delta_j\rho)$. These terms decrease under the other $\Delta_i$, which commute with $\Delta_j$, so their sum is at least $S(\Delta\rho)-S(\rho)$ with $\Delta=\prod_j\Delta_j$. Since $\Delta\rho$ is classical on $Q$, $S(\Delta\rho_{QR})\ge S(\Delta\rho_Q)\ge S(Q)$. The sum is at least $S(Q)-S(QR)=I_c$.
\end{proof}

\begin{theorem}[Price of storage]\label{thm:price}
Let the $n$ qubits of a machine, ancillas included, depolarize at rate $\gamma$ and dephase at rate $1/T_\varphi$. Let there be any further neutral noise, and thermal jumps with parameters $\Gamma$ and $Y$. Let $C$ be the coherent information, given the record, between $R$ and the machine at time $\tau$. Compute $\mathcal I$ from the entropy of $QR$. Then for every adaptive protocol
\[
 \mathcal I\ \ge\ \Bigl[\Bigl(2\gamma+\frac1{T_\varphi}\Bigr)C-\kappa(Y)\Gamma\Bigr]\tau-\bigl(n\log2-C\bigr).
\]
The same bound holds if $\mathcal I$ is computed from the entropy of the machine alone. In particular, to hold $k$ logical qubits for a long time with small error, measurements, resets and net thermal cooling must together remove at least $2\gamma+1/T_\varphi$ bits of entropy per second for each logical qubit.
\end{theorem}
\begin{proof}
Let $M$ be the record. The coherent information $S(QM)-S(QMR)=\sum_mp_mI_c(\rho_m)$ does not increase under operations on $QM$, so it is at least $C$ at all earlier times. By Lemma~\ref{lem:noise}, averaged over the record, $N\ge(2\gamma+1/T_\varphi)C$ throughout. Theorem~\ref{thm:main} applies on $QR$ with the same $\Gamma$, because the jumps act as $K_k\otimes1$, and gives $J\ge-\kappa\Gamma$. Now $\mathcal I=\int(J+N)\,dt+S_c(0)-S_c(\tau)$, with $S_c$ taken on $QR$. Here $S_c(0)\ge0$ and $S_c(\tau)=\sum_mp_mS(Q)_m-C\le n\log2-C$. If $k$ maximally entangled qubits can be recovered with error tending to zero, then $C\to k\log2$ by continuity. On each interval between operations we may restrict $R$ to its support, mix the state with a small multiple of the identity, integrate, and remove the mixture; $S$ and $I_c$ are continuous. So states without full rank are covered. The entropy of the machine alone, given the record, is that of $QR$ plus the coherent information, which no operation increases. So each operation lowers the former by at least as much as the latter. In the last sentence of the theorem all removal is counted: $\mathcal I-\int J\,dt\ge(2\gamma+1/T_\varphi)C\tau-(n\log2-C)$.
\end{proof}

\noindent\textbf{Reading it.}
\begin{itemize}\itemsep1pt
\item \emph{Any code, any decoder.} The operations are assumed perfect, instantaneous and arbitrary, and the classical record is noiseless. Real machines pay more. With $T_\varphi=100\,\mu$s and no other noise, the price is $10^4$ bits per second per logical qubit. Present codes measure far more than this.
\item \emph{How long is long.} The boundary term is negligible when $\tau\gg\frac nk\,(2\gamma+1/T_\varphi)^{-1}$.
\item \emph{$T_1$ can help.} Ben-Or, Gottesman and Hassidim \cite{BGH} show that amplitude damping allows long computation without fresh ancillas. The term $\kappa\Gamma$ is the limit of that help: at most $0.4018$ bits per qubit per $T_1$. We do not charge for the damage that the thermal jumps do to the stored information.
\item \emph{Heat.} If all removed entropy ends in surroundings at temperature $T$, the long-time heat that they receive is at least $k_BT\log2\,(2\gamma+1/T_\varphi)$ per second and logical qubit.
\end{itemize}

\section{How long can a sealed memory last?}
Consider now a machine from which nothing removes entropy: $n$ qubits, noise, and arbitrary perfect unitaries between the noise. This is the model of \cite{BGH}. There it is proved that dephasing destroys a stored half of an EPR pair after $O(n^3)$ steps, by following the entropy of $QR$, while storage for a time of order $n/\log n$ is possible. The authors ask whether the upper bound can be improved.

\begin{theorem}[Sealed memories]\label{thm:sealed}
Let $C$ be the coherent information between $R$ and the $n$ qubits at the end.
\begin{enumerate}\itemsep0pt
\item If each qubit suffers a phase flip with probability $0<p\le\frac12$ in each of $T$ steps, then $C\le\dfrac{n\log2}{1+2pT}$. The sharper coefficient $4p(1-p)$ in place of $2p$ also follows from the complete entropy contraction of Gao and Zhao \cite{GZ}. In particular any recovery with coherent information bounded below by $c>0$ requires $T\le(n\log2-c)/(2pc)$.
\item With continuous dephasing and depolarization, $C\le\dfrac{n\log2}{1+(2\gamma+1/T_\varphi)\tau}$.
\item With depolarization at rate $\gamma$, also $C\le n\log2\;e^{-\gamma\tau}$. For $\gamma>0$ and any recovery with coherent information at least $c>0$, this requires $\tau\le\gamma^{-1}\log(n\log2/c)$.
\item The order in part 1 is optimal when $k$ is at least of order $\log n$: for each $p<\frac12$ there are constants $c,c'>0$ such that, for $c'\log n\le k\le cn$, $k$ logical qubits can be stored for $T\ge c\,n/k$ steps with error tending to zero as $n\to\infty$.
\end{enumerate}
\end{theorem}
\begin{proof}
1. One noise step is $\prod_j\bigl((1-2p)+2p\Delta_j\bigr)=\mathbb E_A\Delta_A$, where $A$ is a random set containing each qubit independently with probability $2p$ and $\Delta_A=\prod_{j\in A}\Delta_j$. By concavity it raises $S(QR)$ by at least $\mathbb E\,G(A)$ with $G(A)=S(\Delta_A\rho)-S(\rho)$. The increment $G(A\cup j)-G(A)=D(\Delta_A\rho\|\Delta_j\Delta_A\rho)$ is nonnegative and decreases as $A$ grows. So $G$ is monotone and submodular with $G(\emptyset)=0$, and adding the qubits in a fixed order gives $\mathbb E\,G(A)\ge2p\,G(\text{all})\ge2p\,I_c$ by Lemma~\ref{lem:noise}. Unitaries on $Q$ preserve $S(QR)$, and $I_c\ge C$ before the end. So $2pTC\le S(QR)_{\rm end}=S(Q)-C\le n\log2-C$.

2. This is Theorem~\ref{thm:price} with $\mathcal I=0$ and $\Gamma=0$.

3. Let $D=n\log2-S(Q|R)$. Depolarization raises $S(QR)$ at a rate of at least $\gamma D$, as shown in the proof of Lemma~\ref{lem:noise}. Other neutral noise and unitaries do not lower $S(QR)$, and $S(R)$ is constant. So $D(\tau)\le e^{-\gamma\tau}D(0)$. Moreover $D(0)\le2n\log2$, and $D\ge I(R{:}Q)\ge2I_c$.

4. Choose a rate $r<1-h_2(p)$, with $h_2$ the binary entropy in bits. There are binary linear codes of length $m$ and dimension $k=\lceil rm\rceil$ that correct independent flips of probability $p$ with error at most $e^{-\alpha m}$, $\alpha>0$. In the conjugate basis they give quantum codes against phase flips. Keep the $n-m$ other qubits in $\ket0$, which phase flips do not affect. In each step write the $m-k$ syndrome bits coherently on fresh ones, correct by a controlled unitary, and never use these again. This lasts $\lfloor(n-m)/(m-k)\rfloor$ steps, which is of order $n/k$, and fails with probability at most $n\,e^{-\alpha m}$. This tends to zero if $m\ge c''\log n$ with $c''>1/\alpha$.
\end{proof}
The operational interpretation is approximate storage. If a recovery of $k$ logical qubits has entanglement fidelity at least $1-\varepsilon$, then by twirling and the entropy of an isotropic state its coherent information is at least $c=k\log2-h(\varepsilon)-2\varepsilon k\log2$, with $h$ the binary entropy in nats; data processing gives $C\ge c$. Whenever $c>0$ the inequalities apply. Exact nontrivial recovery after any positive-strength phase-flip layer is impossible: the noise includes a completely pinched, separable branch of weight $(2p)^n$, and later local operations cannot restore entanglement on that branch. Thus the ceiling above is not a claim of a positive exact-correction lifetime. For one logical qubit this gives $O(n)$ at fixed small error; an independent stronger argument in the companion manuscript \cite{Sealed} establishes the matching $n/\log n$ order for fixed positive noise strength. We do not present the linear scaling as new in light of the complete contraction result \cite{GZ}. Part 3 is in the spirit of \cite{ABIN}; related entropy bounds for tensor powers are in \cite{MSW}.

\section{Relation to earlier work, limits and status}
Lemma~\ref{lem:red} refines a known inequality. Bounding $\log(p_y/p_x)$ by $1-p_x/p_y$ gives $\dot S\ge\sum_k\tr\rho[K_k^\dagger,K_k]$, due to Benatti and Narnhofer \cite{BN}; see also \cite{Ou,Das}. Bounds of dissipation by jump activity go back to \cite{NH}; other upper bounds on fluxes are in \cite{Salazar,Salazar2,LiuNie}. Shiraishi and Saito \cite{SS} bound a heat current by $\sqrt{\Theta\sigma}$, with $\sigma=q+J$ and an activity $\Theta$ of the state. This already implies an upper bound on $q$ in terms of $J$. The frontier here does not depend on the state and is attained for every $Y$. Entropy counting for memories is not new either. Nayak, Chitambar and Varshney \cite{Nayak} bound the entropy that a stable memory must remove in each cycle after fresh encoding, by $n-I_c(\mathcal M^{\otimes n})$ for covariant noise $\mathcal M$, and count measurements with it. Czartowski and Binder \cite{Czartowski} compute the syndrome entropy of given codes. Error correction as a thermodynamic engine is studied in \cite{Dan}. Space overheads are bounded in \cite{Fawzi}, and heating of error-corrected machines is modeled in \cite{Majidy}. The closest microscopic antecedent is Menczel, Flindt and Brandner \cite{MFB}, whose equations (32)--(34) express entropy production in spectral jump pairs and aggregate forward and reverse fluxes by convexity. Their equation (43) further yields a nonlinear trade-off in terms of jump activity and single-jump flux moments, extending the current--dissipation bounds of Shiraishi and co-workers \cite{SST,SS}. In fact, for a common jump entropy, the exact frontier follows from that convex aggregation together with the norm-budget identity in Lemma~\ref{lem:red}: the total activity is $2f(1-f)C+(1-2f)q/Y$, where $C\le\Gamma$ is the sum of the unnormalized spectral weights and $f=f_Y$. Our additional extremal step allows different jump entropies up to $Y$ and identifies a single sharp, dimension-independent boundary for reservoir flux versus system entropy derivative, at a state-independent budget set by the specified jump operators. This also yields its purification endpoint and the feedback frontier at a prescribed rate of net conditional entropy removal. Related operator-norm heat-current scaling bounds \cite{Kamimura}, coherence-dependent current--dissipation bounds \cite{TajimaFuno}, entropy-derivative bounds \cite{BN,Das}, and discrete quantum feedback inequalities \cite{Sagawa} address different or broader resources and do not assert this exact heterogeneous-cap optimization. The complete dephasing contraction underlying the sharper linear sealed-memory bound is already established by Gao and Zhao \cite{GZ}. The present novelty candidate is the exact heterogeneous-cap heat frontier at this norm budget and its feedback interpretation, not the common-jump case, the scalar purification optimization in isolation, the spectral decomposition, or the information-charge bounds. A complete priority audit remains outstanding.

The baths are Markovian with jumps in detailed-balance pairs. For strongly coupled units, local jump operators are an approximation, and heat here means the bookkeeping $s_k$ per jump. The dimension is finite. The rates in Theorem~\ref{thm:price} are necessary, not known to be sufficient, and we do not claim that they are optimal. The principal thermal result is accompanied by a substantial Lean verification, detailed below. The exact source modules were independently replayed, and their named axiom audits use only Lean's standard axioms. The other proofs are retained in writing and are not covered by the standalone formal verification.

\subsection*{Formal-verification scope}
The associated Lean implementation uses finite complex matrices, real continuous functional calculus on Hermitian matrices, and a pinned Lean 4.36.0/mathlib environment. The thermal bound uses the actual Euclidean operator norm of $\sum_k(1+e^{-s_k})(K_k^\dagger K_k+K_kK_k^\dagger)$, the literal Lindblad generator with its paired exponential jumps, and the differentiated von Neumann entropy. In particular, it proves the trace-entropy derivative by polynomial approximation, with no assumption that the moving density matrix commutes with its velocity or has distinct eigenvalues. The main declarations include:
\begin{itemize}\small
\item \texttt{physical\_thermal\_chain}, \texttt{physical\_finite\_frontier\_unital}: the actual instantaneous inequality chain and finite-$Y$ branch including the minimum, with the literal unital neutral contribution.
\item \texttt{physical\_integrated\_frontier\_time\_neutral}, \texttt{physical\_mean\_heat\_bound}: the integrated physical trajectory and mean bound under the stated positive spectral enclosure, velocity and integrability hypotheses.
\item \texttt{qubit\_actual\_frontier}, \texttt{physical\_purification\_ceiling},\newline \texttt{physical\_purification\_attained}, \texttt{kappa\_limit}: literal single-qubit saturation, sharp finite-$Y$ purification, and the limiting positive Lambert root.
\item \texttt{actual\_feedback\_cycle}, \texttt{repeated\_cycle\_limit}, \texttt{adaptive\_physical\_heat\_frontier}: explicit complete Kraus operators and conditional flip, actual repeated-cycle expected heat and entropy removal, and both adaptive flux bounds for synchronized finite record trees with physical Lindblad segments and supplied transition/boundary data. No per-segment frontier premise or entropy-ledger equality is assumed.
\item \texttt{efficient\_measurement\_entropy\_charge}, \texttt{quantum\_reset\_entropy\_charge}: actual finite complete Kraus measurements with one operator per recorded outcome and pure-subsystem reset using actual partial traces, including arbitrary entangled and singular density matrices and zero-probability outcomes. The supporting spectral diagonal entropy bound, rectangular isometry entropy and quantum subadditivity are proved in Lean.
\item \texttt{physical\_operation\_charge}, \texttt{adaptive\_physical\_operation\_charges}: finite synchronized weighted operation ledger, applying the physical entropy charges rather than assuming them. The binding hypothesis identifies expected post-operation entropy in the record transition with the literal conditional Kraus/reset entropy formula.
\end{itemize}
The verified record-tree statements take the probabilities and boundary states as data, with the stated binding to actual operations, and derive the entropy ledger and charge bounds. They do not construct every arbitrary quantum instrument as such a tree. The asynchronous-tree extension, the singular continuous-time trajectory extension and full-rank persistence from weaker hypotheses, arbitrary-scale and multi-bath sharpness beyond the literal single-qubit witness, and the strong-drive stationary attainment argument are also written. The numeric Lambert approximation and bits conversion are not claimed as independently formalized constants. Lemma~\ref{lem:noise}, Theorems~\ref{thm:price} and \ref{thm:sealed}, and the companion's full quantum reverse-entropy and storage theorem have written proofs; the known sharp dephasing contraction is external. None of these broader results is included under the thermal Lean verification label. The frozen standalone package (27 named Challenge targets) passed a clean local sandboxed Comparator run and the bundled paranoid independent checkers (Lean paranoid, lean4lean, nanoda, con-leche and con-ron); 139 source-declaration axiom audits report only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Source checksums matched before and after both runs. This is a local protected check, not an official Palomar receipt or a priority determination. The matching source package and verification report must accompany the released version.

\subsection*{Contributions}
This manuscript was developed primarily using AI assistance. OpenAI ChatGPT/Codex agents contributed to mathematical exploration, proof drafting and criticism, Lean formalization, literature review and release engineering. Claude-assisted work included independent checking and the protected and paranoid verification preflight. Exact model-version identifiers for all contributing agents are not available. John Tripodo directed and supervised the research campaign. AI-assisted review and machine verification are distinct from personal human checking; the contributor's human-review declaration and distribution attestations are recorded separately at submission.


\begin{thebibliography}{99}\small
\bibitem{Spohn} H.~Spohn. Entropy production for quantum dynamical semigroups. \emph{J. Math. Phys.} 19 (1978), 1227--1230.
\bibitem{BN} F.~Benatti and H.~Narnhofer. Entropy behaviour under completely positive maps. \emph{Lett. Math. Phys.} 15 (1988), 325--334.
\bibitem{Ou} C.~Ou, R.~V.~Chamberlin and S.~Abe. Lindbladian operators, von Neumann entropy and energy conservation in time-dependent quantum open systems. arXiv:1601.07874.
\bibitem{Das} S.~Das, S.~Khatri, G.~Siopsis and M.~M.~Wilde. Fundamental limits on quantum dynamics based on entropy change. arXiv:1707.06584.
\bibitem{Sagawa} T.~Sagawa and M.~Ueda. Second law of thermodynamics with discrete quantum feedback control. \emph{Phys. Rev. Lett.} 100, 080403 (2008).
\bibitem{Kamimura} S.~Kamimura, K.~Yoshida, Y.~Tokura and Y.~Matsuzaki. Universal scaling bounds on a quantum heat current. arXiv:2209.05789.
\bibitem{NH} T.~Nishiyama and Y.~Hasegawa. Upper bound for entropy production in Markov processes. \emph{Phys. Rev. E} 108, 044139 (2023).
\bibitem{Salazar} D.~S.~P.~Salazar. Upper bound for quantum entropy production from entropy flux. arXiv:2203.14766.
\bibitem{Salazar2} D.~S.~P.~Salazar. Limiting flux in quantum thermodynamics. arXiv:2311.13536.
\bibitem{LiuNie} J.~Liu and H.~Nie. Universal Landauer-like inequality from the first law of thermodynamics. arXiv:2306.11230.
\bibitem{BGH} M.~Ben-Or, D.~Gottesman and A.~Hassidim. Quantum refrigerator. arXiv:1301.1995.
\bibitem{ABIN} D.~Aharonov, M.~Ben-Or, R.~Impagliazzo and N.~Nisan. Limitations of noisy reversible computation. arXiv:quant-ph/9611028.
\bibitem{MSW} A.~M\"uller-Hermes, D.~Stilck Fran\c ca and M.~M.~Wolf. Entropy production of doubly stochastic quantum channels. arXiv:1505.04678.
\bibitem{SS} N.~Shiraishi and K.~Saito. Fundamental relation between entropy production and heat current. arXiv:1806.09389.
\bibitem{SST} N.~Shiraishi, K.~Saito and H.~Tasaki. Universal trade-off relation between power and efficiency for heat engines. \emph{Phys. Rev. Lett.} 117, 190601 (2016). arXiv:1605.00356.
\bibitem{TajimaFuno} H.~Tajima and K.~Funo. Superconducting-like heat current: Effective cancellation of current-dissipation trade-off by quantum coherence. \emph{Phys. Rev. Lett.} 127, 190604 (2021). arXiv:2004.13412.
\bibitem{MFB} P.~Menczel, C.~Flindt and K.~Brandner. Quantum jump approach to microscopic heat engines. \emph{Phys. Rev. Research} 2, 033449 (2020). arXiv:2005.12231.
\bibitem{Dan} A.~Danageozian, M.~M.~Wilde and F.~Buscemi. Thermodynamic constraints on quantum information gain and error correction: a triple trade-off. arXiv:2112.05100.
\bibitem{Nayak} A.~K.~Nayak, E.~Chitambar and L.~R.~Varshney. Reliable quantum memories with unreliable components. arXiv:2406.05599.
\bibitem{Czartowski} J.~Czartowski and F.~C.~Binder. Energetic costs of subspace quantum error correction. arXiv:2609.03825.
\bibitem{Fawzi} O.~Fawzi, A.~M\"uller-Hermes and A.~Shayeghi. A lower bound on the space overhead of fault-tolerant quantum computation. arXiv:2202.00119.
\bibitem{Majidy} M.~Bilokur, S.~Gopalakrishnan and S.~Majidy. Thermodynamic limitations on fault-tolerant quantum computing. arXiv:2411.12805.
\bibitem{Bandwidth} J.~Tripodo. The bandwidth law: relaxation limits dissipation. Unpublished manuscript, 23 December 2026.
\bibitem{GZ} L.~Gao and L.~Zhao. Sharp entropy contraction coefficients for generalized quantum depolarization. arXiv:2608.19685.
\bibitem{Sealed} J.~Tripodo. How long can a sealed quantum memory last? Unpublished manuscript, 23 December 2026.
\end{thebibliography}
\end{document}